\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp list sizes for random linear codes under list recovery from errors},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\title{Sharp list sizes for random linear codes under list recovery from errors}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
List recovery asks how many codewords can agree with a sequence of input lists outside a prescribed fraction of coordinates. For uniformly random linear codes, we determine the sharp coefficient of the reciprocal gap to capacity in the maximum output list size. The field, the input-list size, and the positive radius strictly below the uniform miss probability are fixed. Block length tends to infinity at each fixed gap before the gap tends to zero. The coefficient is the value of an explicit entropy optimization whose dimension is independent of the gap. We evaluate it for lists omitting one symbol and for pairs over odd fields, and reduce the pair case over even fields to scalar optimizations. Over the four-element field with pairs, an explicit witness gives the strict lower bound $1+\tfrac12\log_4 3$, exceeding both the conjectured coefficient and the uniform fixed-size codebook coefficient throughout the interior radius range. The proof groups large linear witnesses via affine symmetries of the input lists and constructs matching witnesses from conditionally independent tilted symbols.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}

List recovery generalizes list decoding by allowing the receiver to specify several candidate symbols at each coordinate. The maximum number of compatible codewords measures how much ambiguity can remain after this symbolwise information is supplied. Random linear codes combine compact descriptions with rates close to list-recovery capacity. Near capacity, the leading constant in the output list size distinguishes ensembles that otherwise have the same rate and the same order of list size.

Fix a prime power $q$ of characteristic $p$, an input-list size $2\le\ell<q$, and a radius $0<\rho<1-\ell/q$. Let $\mathcal S$ be the family of $\ell$-element subsets of $\mathbb F_q$, with $N=\binom q\ell$. For a code $C\subseteq\mathbb F_q^n$, define
\begin{equation}\label{eq:maximum}
M(C)=\max_{(S_1,\ldots,S_n)\in\mathcal S^n}
   \left|\{c\in C:|\{i:c_i\notin S_i\}|\le\rho n\}\right|.
\end{equation}
Allowing lists of size at most $\ell$ gives the same maximum by enlargement. For $0<\theta<1-\ell/q$, write
\begin{align}
h_\theta&=(1-\theta)\log_q\frac{\ell}{1-\theta}
       +\theta\log_q\frac{q-\ell}{\theta},\label{eq:entropy-function}\\
h&=h_\rho,\qquad R^*=1-h,\qquad K_0=\log_q N,\qquad K=K_0-R^*.\notag
\end{align}
We extend $h_\theta$ continuously at zero. Its derivative on the interior interval is $\log_q((1-\theta)(q-\ell)/(\theta\ell))>0$. It increases from $\log_q\ell$ to $1$. Throughout, $C$ is uniform among the $k_n$-dimensional subspaces of $\mathbb F_q^n$, where $k_n=\lfloor(R^*-\varepsilon)n\rfloor$ and $0<\varepsilon<R^*$.

Our main theorem shows that the maximum output list size has leading term $\Lambda(q,\ell,\rho)/\varepsilon$ with high probability, with block length tending to infinity at each fixed $\varepsilon$ before $\varepsilon$ tends to zero. It gives an exact entropy formula for $\Lambda$. For $q=4$ and $\ell=2$, we obtain
\begin{equation}\label{eq:four}
\Lambda(4,2,\rho)\ >\ 1+\tfrac12\log_4 3\ >\ \log_4 6\ >\ K
\qquad (0<\rho<1/2).
\end{equation}
The witness gives a strict lower bound on the linear-code coefficient. This bound exceeds the uniform-codebook benchmark $\log_4 6$. The exact linear-code coefficient is the value of the optimization in Theorem~\ref{thm:evaluations}. Thus linearity can increase the worst-case output list size at leading order even at positive error radius.

\subsection{Prior work}

Capacity-achieving list decoding and list recovery have been studied extensively both for explicit algebraic families~\cite{guruswami-rudra,guo-li-shangguan-tamo-wootters} and for random linear codes~\cite{guruswami-hastad-kopparty,rudra-wootters,li-wootters}. Resch and Yuan~\cite[Theorems 1.1 and 1.2]{resch-yuan} proved the linear-ensemble lower coefficient $K$ and pinned down the unstructured-ensemble coefficient $K_0$. They conjectured tightness of their linear lower bound. The separation in \eqref{eq:four} disproves that tightness for two-symbol input lists over $\mathbb F_4$ throughout the interior error range. Proposition~\ref{prop:uniform} transfers the unstructured benchmark to a uniformly drawn codebook of the same cardinality as the linear code. Doron, Mosheiff, Resch, and Ribeiro~\cite[Theorems 3 and 7]{doron-et-al} established the $O_{q,\ell,\rho}(1/\varepsilon)$ upper bound in the fixed-field, positive-error setting. For ordinary list decoding, which has $\ell=1$, Silas~\cite{silas} and Yuan and Zhu~\cite{yuan-zhu} obtained sharp list-size estimates.

The implied-type threshold theorem of Mosheiff, Resch, Ron-Zewi, Silas, and Wootters~\cite[Sec.~2.2]{mosheiff-et-al} characterizes occurrence at a fixed witness size through the entropies of all linear projections. Section~\ref{sec:types} gives the counting argument in the form needed here. The rank of a witness can grow as the gap to capacity decreases. To obtain an exact coefficient we bound the dimension of the shared space that controls the witness and identify which affine maps can recur across its many basis directions.

\subsection{Proof overview}

We use Silas's Fourier and small-support reductions~\cite[Secs.~4.2--4.5]{silas} to condition on a bounded-dimensional core and cover the coefficient vectors of a witness by single basis directions with disjoint residual supports modulo that core. In groups occurring with positive limiting frequency, the affine maps preserve the input lists almost surely, and their translation stabilizers bound the dimension needed for the entropy optimization in \eqref{eq:objective}. On the upper-bound side, conditional divergence supplies asymptotically product samples across coordinates, forcing the witness to pass every shifted-list entropy test in \eqref{eq:objective}. Conversely, we repeat the admissible affine maps on conditionally independent symbols drawn from the list-dependent tilted law, so repeated observations of a single shifted list match the minimum in \eqref{eq:objective}. A rank bound for the auxiliary noise in any projection ensures either a large entropy gain or many outputs from a common shifted list. A two-scale perturbation gives strict entropy inequalities for the remaining projections, so the type-counting argument yields the desired list in the random code.

\section{Main results}\label{sec:results}

For $S\in\mathcal S$, let $\mu_{S,\theta}$ put mass $(1-\theta)/\ell$ on each element in $S$ and $\theta/(q-\ell)$ on each element outside $S$. Its entropy is $h_\theta$. We use entropy $H_q$, conditional entropy, mutual information $I_q$, and relative entropy $D_q$, all with logarithms to base $q$. We set $0\log_q0=0$. Put
\begin{equation}\label{eq:d0}
d_0=1+\left\lfloor\frac{K}{h-\log_q\gcd(q,\ell)}\right\rfloor.
\end{equation}
The denominator is positive because $h>\log_q\ell$.

Take an integer $0\le k\le d_0$, a law $P$ of $(T,S)\in\mathbb F_q^k\times\mathcal S$, and a set $\Gamma\subseteq\mathbb F_q^*\times\mathbb F_q^k$ containing $(1,0)$. Say that $(P,\Gamma)$ is admissible if
\begin{align}
\Pr[0\notin S]&\le\rho,\label{eq:zero-miss}\\
H_q(QT)&\ge jh
   &&\text{for every rank-$j$ linear map }Q:\mathbb F_q^k\to\mathbb F_q^j,\label{eq:core-test}\\
\beta S+v\cdot T&=S\ \text{almost surely}
   &&\text{for every }(\beta,v)\in\Gamma.\label{eq:moves}
\end{align}
The operations on $S$ act elementwise, and $v\cdot T$ denotes the field dot product. For any law $P$ on this alphabet, define
\begin{equation}\label{eq:objective}
F_\theta(P)=\min_{Q,b,(a_c)}
  \left\{H_q\left(QT,S+b\cdot T+
       \sum_{c\in\mathbb F_q^*}c\sum_{i=1}^{a_c}G_{c,i}\right)-j h_\theta\right\}.
\end{equation}
The minimum runs over rank-$j$ linear maps $Q$ as in \eqref{eq:core-test}, $0\le j\le k$, vectors $b\in\mathbb F_q^k$, and multiplicities $a_c\in\{0,\ldots,p-1\}$. Given $(T,S)$, the $G_{c,i}$ are independent with law $\mu_{S,\theta}$. A rank-zero projection or a zero-dimensional vector has a singleton alphabet.

\begin{theorem}[Sharp linear-code coefficient]\label{thm:main}
For fixed $q$, $\ell$, and $0<\rho<1-\ell/q$, let
\begin{equation}\label{eq:lambda}
\Lambda(q,\ell,\rho)=\max_{\substack{0\le k\le d_0\\(P,\Gamma)\ \mathrm{admissible}}}
                 |\Gamma|F_\rho(P).
\end{equation}
The maximum is attained. For fixed $(k,\Gamma)$ this is an optimization on one probability simplex with linear constraints and explicit concave entropy superlevel constraints, using an extra variable for the minimum in \eqref{eq:objective}. For every $\eta>0$ there is $\varepsilon_0\in(0,R^*)$ such that for every fixed $0<\varepsilon<\varepsilon_0$,
\begin{equation}\label{eq:limit}
\lim_{n\to\infty}\Pr\bigl[|\varepsilon M(C)-\Lambda(q,\ell,\rho)|<\eta\bigr]=1.
\end{equation}
\end{theorem}

\begin{theorem}[Evaluations for small lists and complements]\label{thm:evaluations}
With the hypotheses and order of limits of Theorem~\ref{thm:main}, the following hold.
\begin{enumerate}
\item If $\ell=q-1$, then $\Lambda=h$. There is a constant $B=B(q,\rho)$ such that for every fixed $0<\varepsilon<R^*$, the bound $M(C)\le\lceil h/\varepsilon\rceil+B$ holds with probability tending to one as $n\to\infty$.
\item If $\ell=2$ and $q$ is odd, put $A=\log_q((q-1)/2)$. Then $\Lambda=\max\{A+h,2A\}$. For odd $q\ge7$, this exceeds $K$ exactly when $0<\rho<\rho_q$, where $\rho_q$ is the unique solution of $h_{\rho_q}=A$ in $(0,1-2/q)$.
\item If $\ell=2$ and $q$ is even, put $L=\log_q2$, $g=\log_q(q-1)$,
$b_q(x)=-x\log_q x-(1-x)\log_q(1-x)$, and
$a_s(x)=b_q(x)+(1-x)\log_q(2^s-1)$. Then
\begin{equation}\label{eq:even-formula}
\Lambda=\max\left(\{K\}\cup
 \left\{2^s\bigl[K+a_s(x)-sh\bigr]:
 \begin{array}{l}
 s\in\mathbb Z,\ 1\le s\le\lfloor g/(h-L)\rfloor,\\
 0\le x\le1,\ a_s(x)+(1-x)g\ge sh
 \end{array}\right\}\right).
\end{equation}
In particular, \eqref{eq:four} holds for $q=4$.
\end{enumerate}
\end{theorem}

\begin{proposition}[Fixed-cardinality transfer of the uniform-codebook benchmark]\label{prop:uniform}
Under the hypotheses of Theorem~\ref{thm:main}, let $C_{\mathrm{set}}$ be a uniform subset of $\mathbb F_q^n$ of size $q^{k_n}$. Then \eqref{eq:limit} holds for $M(C_{\mathrm{set}})$ with coefficient $K_0$. In particular the coefficient is $\log_4 6$ for $q=4$, $\ell=2$.
\end{proposition}

\section{Entropy tests for linear witnesses}\label{sec:types}

The following projection tests are the implied-type criterion of \cite[Sec.~2.2]{mosheiff-et-al} in
the present setting. We include the argument to specify the strictness needed for occurrence and to
handle the fixed-dimension ensemble. Write $\alpha=h+\varepsilon\in(0,1)$ and
$k_n=\lfloor(1-\alpha)n\rfloor$. For fixed $s$, a given independent set of $s$ words is in the
uniform $k_n$-dimensional code with probability
\begin{equation*}
\begin{aligned}
p_s(n)&=\prod_{i=0}^{s-1}\frac{q^{k_n}-q^i}{q^n-q^i}\le q^{-(n-k_n)s},\\
p_s(n)&=(1+o(1))q^{-(n-k_n)s}.
\end{aligned}
\end{equation*}
Use $p_s(n)=0$ if $s>k_n$. The ratio counts ordered independent tuples in the code and in the
ambient space, using transitivity of invertible coordinate transformations. Each nonzero product
factor is bounded by $q^{k_n-n}$, and its ratio to that bound tends to one for fixed $i$.

A row type $P_n$ on an alphabet of fixed size has counts $nP_n(x)$ and type class size
$q^{nH_q(P_n)+O(\log(n+1))}$, uniformly over types. This follows from the multinomial formula and
$\ln m!=m\ln m-m+O(\ln(m+2))$, obtained by upper and lower integral sums of $\ln x$. If a fixed
deterministic row projection $\pi$ is prescribed at every row, the number of completions is zero for
inconsistent counts and otherwise
\begin{equation*}
q^{n[H_q(P_n)-H_q(\pi P_n)]+O(\log(n+1))}.
\end{equation*}
This follows by multiplying the multinomial counts within each output fiber. There are at most
$(n+1)^a$ types on an alphabet of size $a$. Every law is the limit of types obtained by rounding its
masses down to multiples of $1/n$ and adding the remaining mass to a positive-mass atom.

\subsection{Exclusion}\label{sec:exclusion}

For a fixed integer $t\ge2$, a size-$t$ list in a linear code can be translated by one of its words
while translating all coordinate lists by the same word. Its words then have coefficient set
$A\subseteq\mathbb F_q^r$ with $|A|=t$ and $0,e_1,\dots,e_r\in A$, using a basis of $r$ words in the
translated list. Here $1\le r\le t-1$ and the matrix of basis words has rank $r$. For a law of
$(X,S)\in\mathbb F_q^r\times\mathcal S$, where $X$ is the basis row, the feasibility tests are
\begin{equation}\label{eq:feasible}
\begin{aligned}
\Pr[a\cdot X\notin S]&\le\rho &&(a\in A),\\
H_q(LX)&\ge\alpha d &&(\text{every rank-}d\text{ map }L:\mathbb F_q^r\to\mathbb F_q^d,\ d\ge1).
\end{aligned}
\end{equation}
If $A$ has no feasible law, the maximum deficit $\max_L(\alpha\,\operatorname{rank}L-H_q(LX))$ has a
positive minimum on the compact set satisfying just the miss tests (and an empty such set already
excludes $A$). In any such joint row type, choose a map attaining this deficit. The projected matrix
from a witness must have $d$ independent columns in the code. There are at most
$q^{nH_q(LX)+O(\log(n+1))}$ projected matrices per type, each of which, if full rank, has inclusion
probability at most $q^{-n\alpha d}$. There are polynomially many row types and finitely many
$r,A,L$ at fixed $t,\varepsilon$. Hence if all $A$ fail feasibility, $\Pr[M(C)\ge t]\to0$.

\subsection{Occurrence}\label{sec:occurrence}

Let $P_n\to P$ on $\mathbb F_q^r$ have denominator $n$, and suppose $H_q(LP)>\alpha d$ for every map
$L$ of rank $d\ge1$, where $LP$ is the law of $LX$ for $X\sim P$. The support of $P$ spans by the
rank-one tests, so all matrices of type $P_n$ have rank $r$ for large $n$.

Let $Z$ count matrices of type $P_n$ whose columns lie in the code. For two such matrices $U,V$, let
$s$ be the dimension of the intersection of their column spaces. The probability that both occur is
$p_{2r-s}(n)$. For fixed $U$ and $s\ge1$, express a basis for the intersection in the two column
bases. This specifies two rank-$s$ maps $L_1,L_2$ with $UL_1^{\mathsf T}=VL_2^{\mathsf T}$. There
are finitely many choices of maps at fixed $r$. The type-completion bound for $V$ with prescribed
projection $L_2$ shows that, relative to $(\mathbb E Z)^2$, the contribution for $s\ge1$ is bounded
by a finite sum of terms
\begin{equation*}
q^{(n-k_n)s-nH_q(L_2P_n)+O(\log(n+1))}=o(1).
\end{equation*}
The last equality follows from continuity and the strict projection tests. Pairs with $s=0$
contribute at most $p_{2r}/p_r^2=1+o(1)$. It follows that $\operatorname{Var}Z/(\mathbb E
Z)^2=o(1)$, so $\Pr[Z>0]\to1$ by Chebyshev's inequality.

To apply this argument, take a joint law of $(X,S)$ with the strict projection tests on $X$ and with
$\Pr[a\cdot X\notin S]<\rho$ for each distinct coefficient vector $a$ to be evaluated. First
approximate the joint law by types and then apply the argument to their $X$ marginals. In an
occurring matrix, the prescribed $S$ counts can be assigned within each row fiber of $X$. Each
coefficient vector then gives a different codeword because the matrix has full column rank. The
strict miss inequalities give miss fractions at most $\rho$ for all sufficiently large $n$.

\section{Upper bound for the linear ensemble}\label{sec:upper}

\subsection{Relative-entropy budget}\label{sec:divergence}

In a feasible law let $T$ consist of basis evaluations of any $k$-dimensional subspace of
coefficients. Let $\mathsf P$ be the true law of $(S,T,X)$ and $\mathsf Q_T$ the law with the same
$(S,T)$ marginal and with conditionally independent $X_i\sim \mu_{S,\rho}$. Write $D_q(P\|Q)=\sum_x
P(x)\log_q(P(x)/Q(x))$ over positive $P(x)$. Its nonnegativity follows from $\ln u\le u-1$, with
equality only when the laws agree. The expected cross entropy $-\mathbb E\log_q\mu_{S,\rho}(X_i)$ is
at most $h$, since it is increasing and affine in the miss probability and equals $h$ at $\rho$.
Therefore
\begin{equation}\label{eq:budget}
D_q(\mathsf P\|\mathsf Q_T)\le rh-H_q(X\mid S,T)\le K_0+k.
\end{equation}
The second inequality uses $H_q(X)\ge r(h+\varepsilon)$ and $H_q(S,T)\le K_0+k$. By conditional
entropy subadditivity the sum of the marginal divergences on $(S,T,X_I)$ over any disjoint blocks
$I$ is bounded by the same budget. For every real function $F$ on this finite alphabet,
\begin{equation}\label{eq:variational}
D_q(\mathsf P\|\mathsf Q_T)\ln q\ge \mathbb E_{\mathsf P}F-\ln\mathbb E_{\mathsf Q_T}e^F.
\end{equation}
This is nonnegativity of divergence from the law proportional to $e^F\mathsf Q_T$.

\subsection{Reduction to single basis directions}\label{sec:cover}

We adapt the Fourier and small-support arguments of \cite[Secs.~4.2 and 4.3]{silas} to the tilted
laws for input lists. Put $\lambda_0=q\rho/(q-\ell)\in(0,1)$. The tilted input is a mixture of the
uniform field law with weight $\lambda_0$ and the uniform law on $S$ otherwise. Any sum of at least
two independently tilted symbols with nonzero coefficients, plus any deterministic translation, has
miss probability at least
\begin{equation*}
p_0=\lambda_0(1-\ell/q)+(1-\lambda_0)\rho>\rho.
\end{equation*}
Use the uniform component of one input. On its other branch, condition on all inputs except a second
one, since every $\ell$-set has tilted mass at most $1-\rho$. With $u=p_0-\rho$, put
$\zeta=e^{u\rho}(1-p_0(1-e^{-u}))$. Then $\ln\zeta\le u\rho-p_0(u-u^2/2)=-u^2(1-p_0/2)<0$. Choose
the least positive integer $J$ with $\zeta^J<q^{-K_0}/2$ and the least integer $B\ge2$ with $2
e^{u\rho J}q^J(1-\lambda_0)^B<q^{-K_0}/2$.

There cannot be $J$ distinct vectors of $A$ of support size at least two such that every linear
combination with at least two nonzero coefficients has support size at least $B$. In fact, choose a
nonzero $\mathbb F_p$-linear functional $\phi:\mathbb F_q\to\mathbb F_p$ and the character
$\chi(x)=\exp(2\pi i\phi(x)/p)$. The characters $\chi(bx)$ are distinct for $b\in\mathbb F_q$
because multiplication by a nonzero field element is surjective. Their orthogonality follows by
translating the sum of a nontrivial character by an element on which it is nontrivial. The products
of these characters thus give an orthogonal basis on $\mathbb F_q^J$. For fixed $S$ and under
$\mathsf Q_{\varnothing}$, the Fourier coefficients of the $J$ outputs and their product of
marginals agree at characters using at most one output. At a character using two or more, both
coefficients have modulus at most $(1-\lambda_0)^B$. For the joint law, expand the resulting linear
form over its support and use independence and the uniform component. For the product law use the
same bound since the sum of the individual support sizes is at least the support size of the
combined form. Fourier inversion bounds the sum of absolute probability differences by
$2q^J(1-\lambda_0)^B$.

Apply \eqref{eq:variational} with no core variables to $F=u\sum_{j=1}^J(\rho-\mathbf1[a_j\cdot
X\notin S])$. Its true expectation is nonnegative. Under the product of marginals given $S$, the
exponential moment is at most $\zeta^J$. The sum of absolute probability differences times $e^{u\rho
J}$ bounds the change under the joint law given $S$. Our choices yield $\mathbb E_{\mathsf
Q_{\varnothing}}e^F<q^{-K_0}$, contradicting \eqref{eq:budget}–\eqref{eq:variational}.

Greedily take a maximal family with that combination property among vectors of support size at least
two. Its span $U_0$ has dimension at most $J-1$. Every vector of $A$ is in $U_0$ plus a residual of
support size less than $B$. For a vector outside the family of support size at least two, a
combination obstructing its addition must use that vector with nonzero coefficient. Choose one such
decomposition per vector, using residual zero for selected vectors. At a later stage with current
subspace $U'$ let $T$ be its basis evaluations. For $l$ residuals with disjoint supports of size at
least two, use \eqref{eq:variational} with the same sum of miss tests, substituting the
corresponding linear form of $T$ for each subspace component. Conditional on $(S,T)$ under $\mathsf
Q_T$, the residual tests are independent and the exponential moment is at most $\zeta^l$. Thus $l\le
(K_0+\dim U')\ln q/(-\ln\zeta)$. Add the coordinate vectors on a maximal disjoint family's supports
to $U'$, deleting those coordinates from all residuals and absorbing them into the subspace
components. Every residual of size at least two meets the union and shrinks. After at most $B$
iterations there is a subspace $U$ with
\begin{equation*}
A\subseteq \bigcup_{i=1}^r (U+\mathbb F_q e_i),\qquad
\dim U\le k_0,\qquad k_0=b_B,
\end{equation*}
where $b_0=J-1$ and $b_{a+1}=b_a+(B-1)\lceil (K_0+b_a)\ln q/(-\ln\zeta)\rceil$ for $0\le a<B$.

\subsection{Limiting group patterns and entropy tests}\label{sec:limiting-patterns}

Choose $r-k$ coordinate vectors whose cosets form a basis modulo $U$, where $k=\dim U$. Discard the
vectors of $A$ in $U$ and those represented only along the other $k$ directions. Their number is at
most $(k+1)q^{k+1}$. Each remaining group on direction $i$ has a set of pairs $(\beta,v)$
representing $v+\beta e_i$, with $\beta\ne0$ and $v$ in coordinates of a basis of $U$. The
representations are unique and the groups disjoint by independence modulo $U$. Each contains its
basis point $e_i$.

Suppose there are feasible laws for $t=\lceil(\Lambda+\eta)/\varepsilon\rceil$ for some $\eta>0$
along a sequence $\varepsilon\downarrow0$. Below we exhibit a positive candidate for $\Lambda$. Then
$r\to\infty$ by $t\le q^r$. Feasibility and the cross-entropy bound give $\varepsilon r\le H_q(S)\le
K_0$. Pass to a subsequence with fixed $k$, a limiting law $P$ on $(T,S)$, and convergent counts
divided by $r$ for every group pattern. Let $\Gamma$ be the union of the patterns of positive
limiting frequency. From \eqref{eq:budget}, each such pattern has a direction $i$ whose marginal
divergence on $(S,T,X_i)$ tends to zero. The marginal converges to $P_{S,T}\mu_{S,\rho}$, since that
divergence is the continuous difference of cross entropy and conditional entropy and vanishes only
at equality of the conditional laws. For a given affine map in that pattern, the tilted mass of the
preimage of $S$ is at most $1-\rho$. Equality holds only when the preimage is $S$, because the
probabilities on $S$ strictly exceed those outside. Since all true miss tests hold, the limiting law
gives equality almost surely for every move. The core tests and the zero miss test pass to the limit
by continuity. Thus $(P,\Gamma)$ satisfies \eqref{eq:zero-miss}--\eqref{eq:moves} at its current
$k$. Groups of vanishing frequency contribute $o(r)$ points since their sizes are uniformly bounded,
so $t\le|\Gamma|r+o(r)$.

Fix one test $(Q,b,(a_c))$ of $F_\rho$ and put $a=\sum_c a_c$. If $a>0$, partition the retained
basis coordinates into disjoint blocks of size $a$, dropping any remainder. By \eqref{eq:budget}
some block has divergence tending to zero. Its entries $G_1,\dots,G_a$ converge jointly with $(S,T)$
to the conditional product in the test. For $a=0$ use an empty block. Let $c_1,\dots,c_a$ have the
required multiplicities and set $\widetilde S=S+b\cdot T+\sum_{u=1}^a c_uG_u$. Project to $QT$ and
the $r-k-a$ forms $X_i+b\cdot T+\sum_{u=1}^a c_uG_u$ on remaining retained directions. In the basis
consisting of the core forms and retained coordinate vectors, these forms have distinct pivots
outside the core and block. Their rank together with $QT$ is $r-k-a+j$. Each shifted output has the
original miss probability against the shifted list, so its cross entropy is at most $h$. Thus
\eqref{eq:feasible} yields
\begin{equation}\label{eq:shifted-projection}
\varepsilon(r-k-a+j)\le H_q(QT,\widetilde S)-jh.
\end{equation}
Take the limit superior along the subsequence and apply each of the finitely many tests to obtain
$\limsup\varepsilon r\le F_\rho(P)$.

\subsection{Dimension of the symmetry space}\label{sec:compression}

For any feasible pair at finite $k$, enlarge the moves to the group of all allowed moves, using
composition $(\beta,v)(\gamma,w)=(\beta\gamma,v+\beta w)$ and inverse $(\beta^{-1},-\beta^{-1}v)$.
The objective cannot decrease because $F_\rho(P)\ge0$ by the core projection bounds. Let $E$ be the
field span of translation vectors $(1,v)$ and let $s=\dim E$. Basis evaluations $Z$ from those
vectors have $H_q(Z)\ge sh$. For each $S$, each coordinate of $Z$ lies in $H_S=\{z:S+z=S\}$, an
additive subgroup whose cosets partition $S$ and the field. Thus $|H_S|$ divides both $q$ and
$\ell$. We have
\begin{equation*}
sh\le H_q(Z)\le H_q(S)+s\log_q\gcd(q,\ell)\le K+s\log_q\gcd(q,\ell).
\end{equation*}
For the last inequality, there are $\ell N/q$ lists containing zero and $(q-\ell)N/q$ excluding it.
Given a zero miss probability $e\le\rho$, conditioning on the miss and using uniformity as the
entropy upper bound within each category gives $H_q(S)\le K_0-1+h_e$, where $h_0$ is defined by
continuity. This is at most $K$.

Second components of two moves of the same multiplier agree modulo $E$, by multiplying one by the
other's inverse. Equating the products in the two orders modulo $E$ gives
$(1-\gamma)v\equiv(1-\beta)w\pmod E$. If there is a move $(\beta,v)$ with $\beta\ne1$, this puts
every second component in $E+\mathbb F_qv$. Otherwise they belong to $E$. Let $E'$ be the span of
all second components. Since $h>\log_q\ell\ge\log_q\gcd(q,\ell)$, $\dim E'\le d_0$. Replace $T$ by
the basis evaluations of $E'$. The moves keep their distinct labels and are still valid. Every new
core projection and every test in $F_\rho$ lifts with equal rank and identical output to a test on
the old core. Thus $F_\rho$ cannot decrease. Back in the limiting sequence,
$|\Gamma|F_\rho(P)\le\Lambda$, so $\limsup\varepsilon t\le\Lambda$, a contradiction.
Section~\ref{sec:types} now excludes size $\lceil(\Lambda+\eta)/\varepsilon\rceil$ with probability
tending to one for each sufficiently small fixed $\varepsilon$. This implies $\varepsilon
M(C)<\Lambda+\eta$ on that event.

\section{Lower bound for the linear ensemble}\label{sec:lower}

\subsection{Reduction of auxiliary counts}\label{sec:auxiliaries}

The minimum defining $F_\theta$ is unchanged if arbitrary finite multiplicities are admitted.
Condition on the translation orbit $\mathcal O$ of $S$, choose a representative $S_{\mathcal O}$,
and choose a translating symbol $t_S$ with $S=S_{\mathcal O}+t_S$. One can represent each auxiliary
$G_i$ as $t_S+G_i^0$, with the $G_i^0$ independent of each other and of $(S,T)$ given $\mathcal O$,
with law $\mu_{S_{\mathcal O},\theta}$. A block of $p$ auxiliaries with the same coefficient $c$
contributes $c\sum_i G_i^0$, because $pc t_S=0$. Its addition randomly translates the shifted list
given by the remaining auxiliaries. Conditional on $\mathcal O$ and $QT$, the random translation is
independent of that list. Concavity of entropy under mixtures of permutations shows that removing
the block cannot increase that conditional entropy. Since the orbit is recovered from every shifted
list, removal cannot increase joint entropy with $QT$ either. Remove such blocks until all counts
are below $p$.

\subsection{Uniform entropy at large rank}\label{sec:noise}

Fix $k$ and a law $P'$ of $(T,S)$. Given $(T,S)$ draw $Y_1,\ldots,Y_m$ independently with law
$\mu_{S,\theta}$ for $\theta\in[\rho/2,\rho]$. Set $V=(T,Y_1,\ldots,Y_m)$. By row operations, any
rank-$d$ projection can be written as $W=(QT,W_{1:f})$ with $j+f=d$, $Q$ of rank $j$, and after
permuting $Y$,
\begin{equation*}
W_i=Y_i+b_i\cdot T+\sum_{u=1}^{m-f}c_{iu}G_u,\quad i=1,\ldots,f,
\end{equation*}
where $G$ lists the nonpivot $Y$'s. First take a basis of projection rows having zero $Y$
coefficients. The remaining rows have rank $f$ on the $Y$ columns. Choose $f$ pivot columns and
reduce their square matrix to the identity. Write $C_1=(c_{iu})$. Conditional on $(S,T,G)$ the pivot
outputs are independent of one another and each has entropy $h_\theta$. In particular
\begin{equation}\label{eq:pivot-entropy}
H_q(W)=H_q(QT)+f h_\theta+ I_q(W_{1:f};S,T,G\mid QT).
\end{equation}

The following stronger bound controls the rank of the whole noise matrix for every $(S,T)$:
\begin{equation}\label{eq:noise-rank}
H_q(W_{1:f}\mid S,T)\ge f h_\theta+\lambda_\theta(1-h_\theta)\operatorname{rank}_{\mathbb F_q} C_1,
\qquad\lambda_\theta=q\theta/(q-\ell).
\end{equation}
Indeed, represent each nonpivot input as a mixture of a uniform field symbol with probability
$\lambda_\theta$ and a uniform symbol from $S$ otherwise. Expose the independent branch indicators
and the values on the latter branches. With these exposed data fixed, the noise is uniform on a
translate of the image of the active columns, of rank $a$. Choose $a$ rows whose restriction gives
an invertible coordinate projection of that image onto $\mathbb F_q^a$. The outputs on those rows
are jointly uniform since their noise is uniform and independent of the pivot symbols. Given all
nonpivot inputs, the other pivot rows are independent of the chosen rows and contribute
$(f-a)h_\theta$ conditional entropy. Further conditioning can only decrease entropy, so the whole
conditional entropy before exposing the active input values is at least $a+(f-a)h_\theta$. A fixed
independent set of $\operatorname{rank} C_1$ columns has expected $\lambda_\theta\operatorname{rank}
C_1$ surviving columns, all still independent. Averaging proves \eqref{eq:noise-rank}.

Put $\gamma=q\rho(1-h)/(2(q-\ell))>0$ and $B_*=\lfloor(K_0+k+1)/\gamma\rfloor$. If $H_q(W)\le d
h_\theta+K_0+1$, then \eqref{eq:noise-rank} gives $\operatorname{rank} C_1\le B_*$. There are at
most $q^{B_*}$ distinct coefficient rows of $C_1$ and at most $q^k$ different $b_i$. Thus when
$f\ge1$ there are at least $\lceil f/q^{B_*+k}\rceil$ rows with the same pair of coefficient rows.
Conditional on $(S,T,G)$ their symbols are independent with law $\mu_{\widetilde S,\theta}$ where
$\widetilde S=S+b_i\cdot T+\sum_u c_{iu}G_u$ for any one of these rows.

For $v$ independent tilted observations of an unknown list, at any $\theta\in[\rho/2,\rho]$ the
estimator choosing the $\ell$ highest empirical frequencies errs with probability at most
$\min(1,9q/(4v\Delta^2))$, with $\Delta=(1-\rho)/\ell-\rho/(q-\ell)>0$. Indeed, conditional on the
list, each frequency has variance at most $1/(4v)$, and if all frequency errors are less than
$\Delta/3$ the estimate is correct. The union bound with Chebyshev gives the stated estimate, also
when conditioning on additional data leaves this same tilted product. If a variable and its
estimator both take values in the same alphabet of size $N\ge2$, and the error probability is $e$,
the conditional entropy of the variable given the observations is at most
\begin{equation*}
b_q(e)+e\log_q(N-1),\qquad b_q(e)=-e\log_q e-(1-e)\log_q(1-e).
\end{equation*}
This follows by adjoining the error indicator, which is determined by the variable and the
observations, and observing there are at most $N-1$ possibilities on the error event. Use the bound
$K_0$ when the error upper bound exceeds $1/2$, and otherwise substitute the error upper bound in
this expression, which is increasing on $[0,1/2]$. In \eqref{eq:pivot-entropy} the mutual
information is at least $I_q(W_{1:f};\widetilde S\mid QT)$ because $\widetilde S$ is a function of
the tuple $(S,T,G)$. The auxiliary-count reduction now gives
\begin{equation}\label{eq:large-rank}
H_q(W)\ge f h_\theta+H_q(QT,\widetilde S)-H_q(\widetilde S\mid W_{1:f},QT)
\ge d h_\theta+F_\theta(P')-o(1).
\end{equation}
The error bound just given tends to zero uniformly as $d\to\infty$, since $f\ge d-k$. It applies
even when $P'$ varies arbitrarily, with $k,q,\ell,\rho$ fixed. If $H_q(W)>d h_\theta+K_0+1$ the same
conclusion holds because $F_\theta(P')\le H_q(S)\le K_0$ by the test without core projection or
noise.

\subsection{Positive gain without core rows}\label{sec:no-core-rows}

Fix a law $P$ with $F_\rho(P)>0$. When $j=0$, $f=d\ge1$ and $C_1\ne0$, \eqref{eq:noise-rank} gives
gain at least $\gamma$ above $d h_\theta$. If $C_1=0$, one row $Y_i+b_i\cdot T$ has conditional law
$\mu_{S+b_i\cdot T,\theta}$ given $(T,S)$. Under $P$, the entropy of $S+b_i\cdot T$ is at least
$F_\rho(P)>0$ by the rank-zero, no-auxiliary test. The conditional laws differ for distinct shifted
lists, giving strictly positive mutual information with $(T,S)$. The minimum of these gains over
$b_i$ and $\theta\in[\rho/2,\rho]$ is positive by continuity and compactness. It stays bounded away
from zero for all $P'$ sufficiently close to $P$. Equation \eqref{eq:pivot-entropy} gives a uniform
positive gain for this case as well.

\subsection{Strict core tests}\label{sec:strict}

Suppose $P$ satisfies the constraints of Theorem~\ref{thm:main}. For a subspace $L$ of core
coefficient forms write $H(L)$ for the entropy of its basis evaluations under $P$. Call $L$ critical
if $H(L)=h\dim L$, and say it has full support if every vector of basis evaluations has positive
probability. For $L_1,L_2$, the joint evaluations give the evaluations of $L_1+L_2$, and the
evaluations of $L_1\cap L_2$ are a common function. Consequently $H(L_1)+H(L_2)-H(L_1+L_2)-H(L_1\cap
L_2)$ is the conditional mutual information of the two vectors given the intersection evaluations.
Subtracting $h\dim L$ keeps this submodularity by the dimension formula. Nonnegativity of the
feasibility margins then shows that the sum and intersection of critical subspaces are critical, and
that the two evaluation vectors are conditionally independent given the intersection evaluations. If
both have full support, each compatible pair has positive probability by this independence, so their
sum has full support. The sum $L_*$ of all full-support critical subspaces thus is critical and has
full support, including when it is zero.

Let $P^u$ keep the conditional law of $(T,S)$ within each fiber of the $L_*$ evaluation and make
those fibers equiprobable. It preserves the support, and any subspace of $L_*$ then has uniform
evaluations. With $L_\varepsilon=\ln(1/\varepsilon)$ and sufficiently small $\varepsilon>0$, put
\begin{equation*}
a=\varepsilon L_\varepsilon^{1/4},\quad \lambda=\varepsilon/L_\varepsilon^{1/4},\quad
P'=(1-a)P+aP^u.
\end{equation*}
Let $\widehat T$ have law $(1-\lambda)P'_T+\lambda\,\operatorname{Unif}(\mathbb F_q^k)$. For every
rank-$j$ map $Q$ with $j\ge1$,
\begin{equation}\label{eq:core-slack}
\frac{H_q(Q\widehat T)-jh}{\varepsilon}\longrightarrow+\infty.
\end{equation}
Noncritical projections have a fixed positive margin in the limit. For full-support critical
projections, the margin is at least $aj(1-h)$ by concavity under the first mixture and under the
uniform branch. For a critical projection whose support is missing a fraction $c>0$ of the ambient
space, $P'$ has that same support and entropy at least $(1-a)jh$. Under the second mixture the
missing region has mass $\lambda c$. Condition on the two regions and apply concavity on the
original support to obtain entropy at least $(1-\lambda)(1-a)jh+b_q(\lambda c)$. The margin is at
least $\lambda c\log_q(1/(\lambda c))-(a+\lambda)jh$. The ratio $\lambda\ln(1/\lambda)/a$ tends to
infinity and $a/\varepsilon\to\infty$. This proves \eqref{eq:core-slack}, uniformly over the finite
number of core projections at fixed $k$.

\subsection{Construction and limits}\label{sec:construction}

Fix a feasible candidate with $F=F_\rho(P)>0$, and $0<\delta<F$. For fixed small positive
$\varepsilon$, take $m+k=\lfloor(F-\delta)/\varepsilon\rfloor$ and
$\theta=\rho-2\lambda-\varepsilon^2$. With probability $1-\lambda$ draw the core and tilted product
as above under $P'$ at $\theta$. With probability $\lambda$ draw all $m+k$ coordinates of $V$
independently uniformly and take a fixed list $S$. The evaluated points are
\begin{equation*}
\beta e_{k+i}+v^{\mathrm{core}},\quad i=1,\ldots,m,\quad(\beta,v)\in\Gamma,
\end{equation*}
where $v^{\mathrm{core}}$ is $v$ followed by $m$ zeros. These $m|\Gamma|$ points are distinct. All
moves preserve $S$ on the first branch because $P'$ has the support of $P$. Their miss probabilities
in the mixture are at most $(1-\lambda)\theta+\lambda<\rho$. The occurrence argument only requires
miss tests for the displayed coefficient vectors.

Because $\lambda=o(\varepsilon)$, $\theta\in[\rho/2,\rho]$ for small $\varepsilon$ and
$h-h_\theta=o(\varepsilon)$. Also $F_\theta(P')\to F$ by continuity of the finite tests. Choose a
fixed rank cutoff so that the error in \eqref{eq:large-rank} is at most $\delta/4$ above the cutoff.
At those ranks, concavity gives the lower bound from \eqref{eq:large-rank} multiplied by
$1-\lambda$, losing $o(1)$ uniformly since $d\le m+k=O(1/\varepsilon)$. The surplus needed is
$(h+\varepsilon-h_\theta)d\le F-\delta+o(1)$, strictly smaller than the constructed surplus for
small $\varepsilon$. For positive ranks at or below the cutoff, if $j=0$, the fixed positive gain
proved above survives the mixture by concavity. If $j\ge1$, condition on the branch and the core and
nonpivot variables to bound the entropy below by $H_q(Q\widehat T)+f h_\theta$, since the uniform
branch has pivot entropy $f$. Equation \eqref{eq:core-slack} dominates the needed $O(\varepsilon)$
gain at bounded rank. These inequalities give the strict entropy tests of Section~\ref{sec:types}
for all projections at each sufficiently small fixed $\varepsilon$. Approximating the joint law by
types, Section~\ref{sec:types} gives $\Pr[M(C)\ge m|\Gamma|]\to1$ as $n\to\infty$, at this fixed
$\varepsilon$.

For each fixed $(k,\Gamma)$ the feasible set is compact, with entropy continuous on its finite
alphabet. The minimum of the finite tests defining $F_\rho$ is continuous. There are finitely many
$(k,\Gamma)$, giving the claimed attained maximum, which is positive by
Section~\ref{sec:evaluations}. Each test distribution is a linear function of the masses of $P$,
even when it uses auxiliaries, since the sampling rule given $(T,S)$ is fixed. Introducing an
objective variable constrained above by every test thus gives the concave entropy superlevel
description in Theorem~\ref{thm:main}. For a maximizer, $\varepsilon m\ge
F-\delta-(k+1)\varepsilon$. First choose $\delta$ so that $|\Gamma|\delta<\eta/2$, then take
$\varepsilon$ small. This and Section~\ref{sec:upper} prove the two-sided limit in
Theorem~\ref{thm:main} with $n$ tending to infinity at fixed $\varepsilon$.

\section{Evaluation of the coefficient}\label{sec:evaluations}

\subsection{Baseline coefficient}\label{sec:baseline}

Take the empty core, the identity move, and $S$ of mass $1-\rho$ uniformly on lists containing zero
and mass $\rho$ uniformly on lists excluding zero. Its entropy is $K$ by the count in
Section~\ref{sec:compression}, attained here by uniformity within each category and by taking the
zero miss probability equal to $\rho$. This entropy is positive because at least one list in each
category has positive mass. Conditional on a translation orbit $\mathcal O$, choose a representative
$S_0$ and write $S=S_0-Y_0$ where $Y_0$ has law $\mu_{S_0,\rho}$. This realizes the prescribed
conditional law because each translate has $|H_{S_0}|$ representatives, all in $S_0$ exactly if the
translate contains zero. Model the auxiliaries as $G_i=Y_i-Y_0$ with all $Y_i$ independent of each
other and of $Y_0$, each with this same tilted law given $\mathcal O$. Conditional on $S$ the
auxiliary law is the required product, since it is so given $Y_0$ and does not otherwise depend on
$Y_0$. Thus the shifted list has shift
\begin{equation*}
-(1+\textstyle\sum_i c_i)Y_0+\sum_i c_iY_i
\end{equation*}
from $S_0$, for any nonzero auxiliary coefficients $c_i$. At least one coefficient in this entire
expression is nonzero, even with no auxiliaries. The term of a nonzero coefficient has entropy $h$,
so its entropy modulo $H_{S_0}$ is at least $h-\log_q|H_{S_0}|$ by the fiber size. Adding
independent terms on the quotient cannot decrease entropy, by concavity under translations. The list
determines its orbit and its shift class in that orbit. Its entropy is at least $H_q(\mathcal
O)+\mathbb E[h-\log_q|H_{S_0}|]=H_q(S)$, where equality for the unshifted $S$ follows from
uniformity of $Y_0$ within stabilizer cosets. The unshifted test attains the bound. This proves
$\Lambda\ge K$ for all parameters.

\subsection{Lists omitting one symbol}\label{sec:complements}

If $\ell=q-1$, $K=h$. Write $z$ for the omitted symbol. Preserving $S$ is equivalent to fixing $z$.
If $\beta=1$, the shift must vanish almost surely and $v=0$ by the rank-one entropy constraint. If
$\beta\ne1$, then $z=v\cdot T/(1-\beta)$, and the rank-zero test shifting by $-v\cdot T/(1-\beta)$
produces a constant set with no auxiliaries. Thus a candidate with positive value has only the
identity move and $F_\rho(P)\le H_q(S)\le h$. The baseline gives equality.

For the additive bound at any fixed permitted $\varepsilon$, put $J_0=(q-1)q^{k_0}$,
$D_0=(k_0+1)q^{k_0+1}$, $\delta_0=h/(4J_0)$ and $a=(1-\rho)/(q-1)>\rho$. The groups in
Section~\ref{sec:upper} have at most $J_0$ points each and discard at most $D_0$ points. If $t\ge
h/\varepsilon$, $t>2D_0$ and $r>2k_0$, then $t\le J_0r+D_0$ gives $\varepsilon r\ge h/(2J_0)$ and
$\varepsilon(r-k)\ge\delta_0$. For each $b\in\mathbb F_q^k$, project to $X_i+b\cdot T$ on all $r-k$
retained directions. Its rank is $r-k$ by the basis pivots, and each coordinate has the original
miss against the shifted list. The cross-entropy bound and \eqref{eq:feasible} give
\begin{equation*}
H_q(z+b\cdot T)\ge \varepsilon(r-k)\ge\delta_0.
\end{equation*}
Let $c_0=\min\{\Pr[Z\ne0]:Z\text{ is field-valued},\ H_q(Z)\ge\delta_0\}>0$ by compactness. In a
retained group, a nonidentity move fails to fix $z$ with probability at least $c_0$. For $\beta=1$
this uses $H_q(v\cdot T)\ge h$, and for $\beta\ne1$ it uses the shifted entropy just proved with
$b=-v/(1-\beta)$. Under the marginal reference law in \eqref{eq:budget}, the transformed input
equals $z$ with probability $\rho$ conditional on the map fixing $z$, and with probability $a$
otherwise, because the preimage of $z$ then lies in $S$. Its reference miss probability is thus in
$[\rho+(a-\rho)c_0,a]$, whereas the true probability is in $[0,\rho]$. Set
\begin{equation*}
\kappa=\min_{\substack{0\le x\le\rho\\
                  \rho+(a-\rho)c_0\le y\le a}}
D_q(\operatorname{Bern}(x)\|\operatorname{Bern}(y))>0.
\end{equation*}
Continuity and positivity away from equality give strict positivity on this compact domain. Grouping
the marginal divergence by the two miss outcomes gives this binary divergence plus nonnegative
conditional divergences. By \eqref{eq:budget}, at most $(K_0+k_0)/\kappa$ groups have a nonidentity
move. The other groups have one point each. Hence $t\le r+D_0+J_0(K_0+k_0)/\kappa$ and $\varepsilon
r\le H_q(S)\le h$ from the unshifted cross-entropy bound. Choose
\begin{equation*}
B=\left\lceil\max\{2D_0,\ D_0+2J_0k_0,\ D_0+J_0(K_0+k_0)/\kappa\}\right\rceil.
\end{equation*}
For $t=\lceil h/\varepsilon\rceil+B+1$, feasibility would imply $r>2k_0$ by the group sizes. The
preceding bounds apply and contradict $t>h/\varepsilon+B$. Section~\ref{sec:types} proves the
additive bound at each fixed $\varepsilon$.

\subsection{Pairs in odd characteristic}\label{sec:odd}

Every pair has a unique midpoint $M$ and unordered direction $D'=\{d,-d\}$ with $d\ne0$. The only
affine symmetries are the identity and $x\mapsto -x+2M$, by fixing or swapping the two points. A
multiplier-one move must have $v=0$, and two swaps cannot have different shift forms since their
difference would be a nonzero form of entropy zero. If a swap exists with coefficient $v$, then
$M=v\cdot T/2$. The rank-zero centering test with no auxiliaries gives $F_\rho(P)\le H_q(D')\le A$.
With only the identity, the upper bound is $K=A+h$. To attain $2A$, choose $D'$ uniformly among
unordered directions, sample $T\sim\mu_{D',\rho}$ given $D'$, and set $S=D'+T$. Then $\Pr[0\notin
S]=\rho$ by symmetry, and $H_q(T)\ge H_q(T\mid D')=h$. Use the identity and $(-1,2)$ on the
one-dimensional core. Every shifted list determines $D'$. Its entropy is at least $A$, and its
entropy jointly with a rank-one core evaluation is at least $H_q(T,D')=A+h$. Thus all tests yield at
least $A$, and the centering test yields equality. The baseline gives $\max(K,2A)$. For odd $q\ge7$,
$\log_q2<A<1$ and strict monotonicity of $h_\rho$ proves the interval claim.

\subsection{Pairs in characteristic two}\label{sec:even}

Each pair has a unique nonzero difference $D(S)$ and is a translate of $D(S)\mathbb F_2$. A
preserving affine map must have multiplier one, since it preserves the difference. Its shift belongs
to $D(S)\mathbb F_2$. Choose a binary basis $v_1,\dots,v_s$ for the binary span of all translation
forms, so $|\Gamma|\le2^s$. These forms are independent over the field. Indeed, a nonzero field
relation would, after evaluating, dividing by $D(S)$, and expanding its coefficients in a binary
basis of the field, yield a nonzero binary combination evaluating to zero almost surely. Its
coefficient vector is nonzero by binary independence, contradicting the rank-one constraint.

If $s=0$, the value is at most $K$. Otherwise set $Z=(v_1\cdot T,\dots,v_s\cdot T)=D(S)A_0$ for a
binary vector $A_0$. Put $x=\Pr[A_0=0]$. Then $H_q(A_0)\le a_s(x)$ by conditioning on zero, and
$H_q(Z)\le a_s(x)+(1-x)g$ by encoding $Z$ via $A_0$ and a nonzero scalar when $A_0\ne0$. Also
$H_q(Z,S)\le K+a_s(x)$ because $Z$ is determined by $(A_0,S)$. By the core tests and the definition
of $F_\rho(P)$, $sh\le H_q(Z)$ and $F_\rho(P)\le H_q(Z,S)-sh$. Since $a_s(x)\le sL$, this proves
$s(h-L)\le g$, and provides the upper bound in \eqref{eq:even-formula} using $F_\rho(P)\ge0$.

For any $s,x$ feasible in (2), give $A_0$ mass $x$ on zero and uniform mass on the nonzero binary
vectors otherwise. Let $D'$ be independent uniform on $\mathbb F_q^*$ and set $T=D'A_0$. Nonzero $T$
determines both variables, so $E=H_q(T)=a_s(x)+(1-x)g\ge sh$. To see that $H_q(QT)\ge (j/s)E$ for
every rank-$j$ map, minimize $H_q(U(T))-(E/s)\dim U$ over subspaces $U$ of core forms, where $U(T)$
is the vector of basis evaluations. This function is submodular by the argument in
Section~\ref{sec:lower}, so sums and intersections of minimizers are minimizers. The greatest
minimizer is invariant under $\mathrm{GL}_s(\mathbb F_2)$ by invariance of the law of $T$. The only
field subspaces invariant under this group are zero and the full space. For $s\ge2$, take a vector
of a nonzero invariant subspace with a nonzero $i$th coordinate. Adding that coordinate into each
other coordinate by transvections, and subtracting the original vector, yields nonzero multiples of
all unit vectors except possibly $e_i$. A further transvection using one of these yields $e_i$ as
well. The claim for $s=1$ follows directly. Since both zero and the full space have value zero, the
minimum is zero. This proves all the core constraints.

Write $\pi:\mathbb F_q\to\mathcal B=\mathbb F_q/\mathbb F_2$ for the additive quotient, and choose a
representative $d(b)$ for each coset. Take $B_0$ independent of $(D',A_0)$ with mass $1-\rho$ on the
zero coset and mass $\rho/(q/2-1)$ on each other coset. Set $H_B=H_q(B_0)$ and
\begin{equation*}
S=D'(\mathbb F_2+d(B_0)).
\end{equation*}
The list determines $(D',B_0)$, and its zero miss probability is $\rho$. A uniform bit plus $d(B_0)$
has tilted law for $\mathbb F_2$, so $h=L+H_B$ and $K=g+H_B$. The $2^s$ binary shifts preserve $S$.
The dimension is permitted since $s\le g/(h-L)\le K/(h-L)$.

Each auxiliary can be sampled as $G_i=D'(U_i+d(B_i)+d(B_0))$, with $U_i$ new independent uniform
bits and $B_i$ new independent copies of $B_0$, all independent of the core and list. Given
$(D',A_0)$, the shifted list is specified by its normalized coset in $\mathcal B$. With no
auxiliaries, this is a deterministic translate of $B_0$. With an auxiliary of nonzero coefficient
$c_i$, further condition on $B_0$ and all auxiliary variables except $U_i,B_i$. The coset is then a
translate of $\pi(c_i(U_i+d(B_i)))$, with entropy at least $h-L=H_B$ by the fiber size and
invertible scaling. Consequently every test satisfies
\begin{equation*}
H_q(QT,\widetilde S)\ge g+H_q(QA_0)+H_B=K+H_q(QA_0).
\end{equation*}
Here $\widetilde S$ determines $D'$, and given $D'$ the core output determines $QA_0$. Conditional
coset entropy given $(D',QA_0)$ is at least that given $(D',A_0)$. The restriction of $Q$ to binary
inputs has binary rank at least $j$, since $j$ independent field columns are also binary
independent. Thus $H_q(QA_0)\ge a_s(x)-(s-j)L$, using its fiber size. Subtracting $jh$ gives
$F_\rho(P)\ge K+a_s(x)-sh$ because $h\ge L$. The full-core test with no shift attains equality, as
$(T,S)$ and $(D',A_0,B_0)$ determine one another. This proves \eqref{eq:even-formula} together with
the baseline. The domains for $x$ are compact. For $q=4$, take $s=1,x=1/4$. The core entropy is
$1\ge h$, and substitution gives $2[K+a_1(1/4)-h]=1+\tfrac12\log_4 3$. The constraint is strict
since $h<1$. A small increase in $x$ preserves feasibility and increases $a_1(x)=b_4(x)$ since
$x=1/4<1/2$. Thus the displayed witness value is strictly below the exact coefficient. It exceeds
$\log_4 6=\tfrac12+\log_4 3$ because $\log_4 3<1$. Also $K=\log_4 6-R^*<\log_4 6$.

\section{Uniform fixed-size codebooks}\label{sec:uniform}

We prove Proposition~\ref{prop:uniform}. For any input sequence $(S_1,\ldots,S_n)$,
the number of words with exactly $i$ misses is $\binom ni\ell^{n-i}(q-\ell)^i$.
The binomial probability of $i$ successes at parameter $i/n$ is at most one,
so this count is at most $q^{n h_{i/n}}$. Monotonicity of $h_\theta$ shows
that the recovery region has size at most $(n+1)q^{nh}$. In a uniform
subset of size $q^{k_n}$, the probability that any specified $t$ distinct
words are included is at most $q^{-(n-k_n)t}$. Indeed, conditional on
including the first $i$ words, the inclusion probability for the next is
$(q^{k_n}-i)/(q^n-i)\le q^{k_n-n}$, until the set size is exhausted.
Summing over all $N^n$ input sequences and then over the $t$-subsets of
their recovery regions gives the expectation bound
\begin{equation}\label{eq:uniform-upper}
N^n(n+1)^t q^{nht-(n-k_n)t}\le (n+1)^t q^{n(K_0-\varepsilon t)}.
\end{equation}
For $t=\lceil(K_0+\eta)/\varepsilon\rceil$ this tends to zero as
$n\to\infty$ at fixed $\varepsilon$.

For the lower bound, let $\varepsilon'=\varepsilon+\varepsilon^2$
and take the Bernoulli codebook of rate $R^*-\varepsilon'$ from
\cite[Theorem~1.2]{resch-yuan}. At each sufficiently small fixed
$\varepsilon$, that theorem gives a maximum output list size at least
$\lfloor K_0/\varepsilon'-1\rfloor$ with probability tending to one.
If $J_n$ is the codebook cardinality, then
\begin{equation}\label{eq:binomial-coupling}
\frac{\mathbb E J_n}{q^{k_n}}\le q^{1-\varepsilon^2 n}.
\end{equation}
Choose an independent uniform permutation of $\mathbb F_q^n$ and take
its first $J_n$ entries for the Bernoulli codebook and its first
$q^{k_n}$ entries for $C_{\mathrm{set}}$. Conditional on $J_n$, the
Bernoulli codebook is a uniform subset of that size, so this coupling
has the required marginals. By Markov's inequality and
\eqref{eq:binomial-coupling}, the Bernoulli codebook is contained in
$C_{\mathrm{set}}$ with probability tending to one. Monotonicity of
$M$ gives the same list-size lower bound for $C_{\mathrm{set}}$.
Finally,
$\varepsilon\lfloor K_0/(\varepsilon+\varepsilon^2)-1\rfloor
 \ge K_0/(1+\varepsilon)-2\varepsilon$.
Together with \eqref{eq:uniform-upper}, this proves the stated limit.

\section{Conclusion}\label{sec:conclusion}

The coefficient in \eqref{eq:lambda} is determined by the affine
symmetries of the input lists and the entropy available in every
projection of the shared variables. Its characteristic-two evaluation
shows that list-recovery performance can depend on algebraic relations
among input symbols at any fixed interior radius, even when the linear
and unstructured ensembles have the same list-size order.

\section*{Data and code availability}
This paper is a theoretical mathematical proof; no empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}